\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textnormal{doi:#1}}}

\title[Third-derivative bounds and fixed phases]{Sargos's long-sum conjecture for the third derivative test and cancellation for fixed phases}
\author{Y. T. Miah}
\date{26 December 2026}
\hypersetup{pdftitle={Sargos's long-sum conjecture for the third derivative test and cancellation for fixed phases},pdfauthor={Y. T. Miah}}
\begin{document}
\begin{abstract}
Sargos asked whether the exponent $1/6$ in the third derivative test
can be improved uniformly for long sums when only the size of the third
derivative is prescribed. Fix $0<a<b$. For every sufficiently
small $\lambda>0$ and every integer $M\ge\lambda^{-1}$, we construct a
smooth phase $f$ with $a\lambda\le f'''\le b\lambda$ for which
$\bigl|\sum_{n=1}^M \exp(2\pi i f(n))\bigr|\gg_{a,b} M\lambda^{1/6}$.
The lower bound matches the classical upper bound, answering Sargos's
question in the negative when the phase may vary with the length. Combining the construction with
short cubic sums also determines the order of the supremum at every
length. For a single fixed $C^3$ phase $F$ with $a\le F'''\le b$,
the sums with phase $M^2F(n/M)$ are instead $o_F(M^{5/6})$, uniformly
over subintervals and real linear and quadratic twists. This improvement
is uniform on compact $C^3$ families, but there is no prescribed rate
valid for every fixed phase.
\end{abstract}
\maketitle
\section{Introduction}

For a real phase $f$, write $e(f)=\exp(2\pi i f)$. The classical third
derivative test estimates an exponential sum from the size of $f'''$ alone.
When $f'''$ lies between two positive multiples of a small number $\lambda$,
the leading bound for a long sum of length $M$ is $M\lambda^{1/6}$.
Sargos asked whether the exponent $1/6$ can be increased without a further
condition on the phase. Robert and Sargos attribute this question to
his Nancy conference contribution \cite{Sargos2000}; see
\cite[\S1.1, (1.4)]{RobertSargos2003} and
\cite[Conjecture 1]{Robert2005}. Robert's later formulation
\cite[author manuscript, \S13.1]{Robert2016} asks about the supremum of
$\sum_{n=1}^M e(M^2F(n/M))$ over a fixed positive band for $F'''$.

There are two logically distinct extremal problems. At a given length,
one may take a supremum over phases; alternatively, one may fix a
phase once and then let the length tend to infinity. A matching lower
bound in the first problem does not supply a single fixed extremizer
for infinitely many lengths. We prove a lower bound at every
sufficiently large length in each such band. The construction uses many short intervals. Averaging two common
lower-degree coefficients makes the sum of the local magnitudes large;
small signed perturbations then turn those local magnitudes into a large
complete sum. The choice of phase may depend on the length. For a fixed
phase there is a different conclusion: the normalized sum tends to zero,
uniformly even when real linear and quadratic terms are allowed to move.
The two assertions are compatible because there is no prescribed rate of
this convergence on the full third-derivative class.

Let
\[
 \mathcal F_3(a,b)=
 \{F\in C^3([0,1],\mathbb R):a\le F'''(x)\le b\ (0\le x\le1)\},
 \qquad 0<a<b,
\]
and put
\[
 \begin{aligned}
 S_M(F;u,v;I)&=\sum_{n\in I\cap\mathbb Z}
       e\bigl(M^2F(n/M)+un+vn^2\bigr),\\
 S_M(F)&=S_M(F;0,0;[1,M]).
 \end{aligned}
\]
Here and below an interval in a summation sign may have real endpoints;
only its integer sites are summed.

\begin{theorem}[The varying-phase extremum]\label{thm:sharp}
Fix $0<a<b$. There are positive constants $c$, $C$ and $\lambda_0$,
depending only on $a,b$, with the following properties.
For $0<\lambda\le\lambda_0$ and every integer
$M\ge4\lceil\lambda^{-1/3}\rceil$, there is a real smooth function $f$ on
$[0,M]$ such that
\begin{equation}\label{eq:sharp-lower}
 a\lambda\le f'''\le b\lambda,
 \qquad
 \left|\sum_{n=1}^M e(f(n))\right|\ge cM\lambda^{1/6}.
\end{equation}
For $M\ge\lambda^{-1}$, the supremum over the same derivative band is
at most $CM\lambda^{1/6}$. In particular,
\begin{equation}\label{eq:band-extremum}
\begin{split}
 0<&\liminf_{M\to\infty}M^{-5/6}
             \sup_{F\in\mathcal F_3(a,b)}|S_M(F)|\\
 \le&\limsup_{M\to\infty}M^{-5/6}
             \sup_{F\in\mathcal F_3(a,b)}|S_M(F)|<\infty.
\end{split}
\end{equation}
The lower supremum may be restricted to smooth functions.
\end{theorem}

In Robert's formulation \cite[author manuscript, \S13.1]{Robert2016},
a positive \emph{limsup} for some band would suffice.
Equation~\eqref{eq:band-extremum} gives a positive \emph{liminf}
for every fixed nontrivial band. There is already a sharp example at
$M\asymp\lambda^{-2/3}$: the dyadic $x^{3/2}$ phase in
\cite[author manuscript, Lemma~7]{Robert2016}. That example alone
does not reach $M\ge\lambda^{-1}$. In particular the short-sum improvements do
not lower the leading exponent. The bound
$M\lambda^{1/6}+\lambda^{-1/3}$ of Gritsenko
\cite{Gritsenko} and independently Sargos \cite{Sargos1995}, as
recorded in \cite[\S1.1, (1.3)]{RobertSargos2003}, makes the first
term dominant already when $M\ge\lambda^{-1/2}$. This improves
the \emph{length range} of the leading term, not its exponent
on the longer intervals at issue here. Combining that previously known upper
bound with a short coherent cubic and the varying-phase construction gives
the complete order of the supremum at every length, including both
transition ranges (Corollary~\ref{cor:all-lengths}).

Taking $M=\lceil\lambda^{-2}\rceil$ in
\eqref{eq:sharp-lower} rules out every uniform estimate
$O(M\lambda^{1/6+\delta})$ with $\delta>0$ in the long-sum range of
Sargos's question. The construction imposes comparability of the third
derivative. Robert's theorem under the additional hypothesis that this
derivative is monotone gives an improvement of $1/1354$
\cite[Theorem 1]{Robert2005}; that hypothesis therefore makes an essential
difference. Theorem~1 of \cite{RobertSargos2003}, on the other hand,
averages over a family of frequencies; its gain cannot be read as a
pointwise improvement for every admissible phase. The classical
unrestricted upper bound is the third derivative test, for example
\cite[Theorem 2.6]{GK1991}.

\begin{theorem}[A fixed phase]\label{thm:fixed}
If $F\in C^3([0,1],\mathbb R)$ and $0<a\le F'''\le b$, then
\begin{equation}\label{eq:fixed-main}
 \sup_{u,v\in\mathbb R}\ \sup_{I\subseteq[1,M]}
       |S_M(F;u,v;I)|=o_F(M^{5/6}).
\end{equation}
The convergence is uniform on every compact subset of this $C^3$ class
on which the lower bound for $F'''$ is positive.
\end{theorem}

There is an important subclass already covered by Robert's stronger
power bound \cite[Theorem~1]{Robert2005}: if $F'''$ is monotone on each
of finitely many intervals, the left side of \eqref{eq:fixed-main}
is $O_F(M^{5/6-1/1354})$. Indeed each restricted third derivative
of $M^2F(x/M)$ has size $\asymp M^{-1}$; extend it by its endpoint
constants and integrate three times, matching the original quadratic
jet. On an arbitrary subinterval write the sum as a difference of
two sums from an origin $M$ sites to its left. Both lengths are
$\asymp M$, or may be made a larger fixed multiple of $M$ to meet
the long-sum hypothesis. The twists do not alter the third derivative.
This covers in particular phases real analytic on a neighborhood of
$[0,1]$ in the stated band: either $F^{(4)}$ vanishes identically
or it has only finitely many zeros there. No such finite partition
is assumed in Theorem~\ref{thm:fixed}.

The compactness qualification supplies a common modulus of continuity for
the third derivatives. A bounded ball in $C^3$ does not supply it. The
following statement describes the resulting lack of a rate.

\begin{theorem}[No prescribed rate]\label{thm:category}
Let $0<a<b$ and let $\omega_M>0$ be any prescribed sequence tending to
zero. In the open subset
\[
 \mathcal U(a,b)=\{F\in C^3([0,1],\mathbb R):a<F'''<b\}
\]
there is a dense residual set of functions for which
\begin{equation}\label{eq:category}
 \limsup_{M\to\infty}
       \frac{|S_M(F)|}{\omega_M M^{5/6}}=\infty.
\end{equation}
The residual set may depend on the prescribed sequence.
\end{theorem}

In particular there is one dense residual set on which the untwisted
full-interval sum has upper power exponent \emph{exactly} $5/6$:
take $\omega_M=1/\log(2M)$ in Theorem~\ref{thm:category} and combine
the resulting subsequence with Theorem~\ref{thm:fixed}. The logarithmic
choice already defeats every fixed power improvement on that same
subsequence. This does not produce one phase defeating every
prescribed rate: for any fixed $F$, the normalized absolute sum tends
to zero, so the square root of that sum plus $1/M$ is itself a null
rate along which the quotient remains bounded.

We also prove two related statements. The fixed-phase conclusion extends
to $\sum e(TF(n/N)+un+vn^2)$ when
$T/N^{3/2}\to\infty$ and $T/N^3\to0$, with scale
$\sqrt N\,T^{1/6}$ (Theorem~\ref{thm:two-scale}). For a finite
derivative neighborhood of fixed depth $k$ around any prescribed
$C^k$ reference phase, the corresponding
extremum has the lower bound
$\min\{N,\sqrt T,\sqrt N\,T^{1/(2k)}\}$
(Theorem~\ref{thm:finite-depth}). These statements distinguish the effect
of fixing a phase from the effect of controlling only finitely many
derivatives of a varying phase.

The elementary construction and the category argument occupy
Section~\ref{sec:lower}. The fixed-phase proof uses cancellation in a
homogeneous sum over a two-dimensional lattice. Section~\ref{sec:lattice}
proves the needed lattice average, including its uniformity under
arbitrary characters. Section~\ref{sec:fixed} obtains the original sums
by centered differencing and stationary phase. The last section treats
finite derivative neighborhoods, using a separate fourth moment when
the quadratic coefficient ranges over only a short interval.

All implicit constants may depend on fixed derivative bands, fixed compact
supports, and parameters explicitly declared fixed. Little-oh statements
are taken in the displayed limiting regime. A compact family of phases
always refers to the indicated $C^k$ topology.

\section{Local moments and complete sums}\label{sec:lower}

We first record the moment calculation behind the construction. It
requires no special property of the initial phase.

\begin{lemma}\label{lem:local-moments}
Let $(c_n)$ be a finitely supported sequence of complex numbers and let
$U,V$ be independent and uniform on $[0,1]$. For
$A(U,V)=\sum_n c_ne(Un+Vn^2)$ and $D=\sum_n|c_n|^2$, one has
\[
 \mathbb E|A|^2=D,
 \qquad
 \mathbb E|A|^4=2D^2-\sum_n|c_n|^4\le2D^2.
\]
Consequently $\mathbb E|A|\ge\sqrt{D/2}$.
If instead $V$ is uniform on $[0,\rho]$, where $0<\rho\le1$,
then $\mathbb E|A|^2=D$, $\mathbb E|A|^4\le2D^2/\rho$, and
$\mathbb E|A|\ge\sqrt{\rho D/2}$.
\end{lemma}

\begin{proof}
Integration in $U$ proves the second-moment identity. In the full
fourth moment, integration in $U,V$ leaves precisely the quadruples with
\[
 n_1+n_2=n_3+n_4,
 \qquad n_1^2+n_2^2=n_3^2+n_4^2.
\]
The products also agree, so the two unordered pairs agree. Their two
permutations give $2D^2$, with the repeated diagonal subtracted once.
For the restricted $V$ interval, nonnegativity bounds the fourth moment
by $1/\rho$ times its integral over the full square. Finally, H\"older's
inequality gives
\[
 \mathbb E|A|\ge
       \frac{(\mathbb E|A|^2)^{3/2}}{(\mathbb E|A|^4)^{1/2}}.
 \qedhere
\]
\end{proof}

For complex numbers $z_1,\ldots,z_J$, there are signs
$\delta_j\in\{-1,1\}$ for which
\begin{equation}\label{eq:projection}
 \left|\sum_j\delta_jz_j\right|
       \ge\frac2\pi\sum_j|z_j|.
\end{equation}
Indeed, the average over directions of the sum of the absolute real
projections is $(2/\pi)\sum_j|z_j|$. Choose a direction attaining at
least this average, and choose each sign to make its projection
nonnegative.

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:sharp}]
Fix $w\in C_c^\infty(0,1)$ with $0\le w\le1$ and $w=1$ on
$[1/3,2/3]$. Put $H=\lceil\lambda^{-1/3}\rceil$ and tile
$[0,M]$ by $J=\lfloor M/H\rfloor$ complete intervals. Write
$w_j(x)=w((x-jH)/H)$, $0\le j<J$, and set
\[
 f_0(x)=\frac{a+b}{12}\lambda x^3+Ux+Vx^2,
 \qquad A_j=\sum_{n=1}^M w_j(n)e(f_0(n)).
\]
For sufficiently large $H$, the quantity
$D_j=\sum_nw_j(n)^2$ is at least $H/4$. Lemma~\ref{lem:local-moments}
therefore gives $\mathbb E|A_j|\ge\sqrt{H/8}$.
Linearity of expectation supplies one common pair $U,V$ such that
\[
 \sum_j|A_j|\gg J\sqrt H\gg M/\sqrt H.
\]
Choose signs by \eqref{eq:projection}. For $0<c<1/2$, consider
\begin{equation}\label{eq:arcsine-phases}
 f_\pm(x)=f_0(x)\pm\frac1{2\pi}
                   \sum_j\delta_j\arcsin(cw_j(x)).
\end{equation}
The supports are disjoint. For each fixed order $d$, the $d$th
derivative of the added term is bounded by $C_{d,w}cH^{-d}$, uniformly
for $0<c\le1/2$. At the joins all derivatives vanish. Since
$H^{-3}\le\lambda$, a fixed sufficiently small $c=c(a,b,w)>0$
keeps both third derivatives in $[a\lambda,b\lambda]$.

At every integer site the exact sine identity yields
\[
 \sum_{n=1}^M e(f_+(n))-\sum_{n=1}^M e(f_-(n))
       =2ic\sum_j\delta_jA_j.
\]
The sites outside the bump supports cancel as well. At least one
complete sum has modulus at least $c|\sum_j\delta_jA_j|$.
As $H\le2\lambda^{-1/3}$ for small $\lambda$, this is the required
lower bound.
\end{proof}

The failure of compactness in the length-dependent lower bound
can be seen directly at $\lambda=M^{-1}$, before any estimate on
the sum. Put $F_M(t)=M^{-2}f_\pm(Mt)$ and
$\eta=(2\pi)^{-1}\arcsin(cw)$. On one complete tile the contribution
to $F_M'''$ is $\pm\delta_j(M/H^3)\eta'''((Mt-jH)/H)$.
The cubic background has constant third derivative and the twists
have zero third derivative. Choose two fixed arguments at which
$\eta'''$ differs. The normalized points are $O(H/M)=O(M^{-2/3})$
apart, but the difference of their third derivatives is bounded
away from zero, since $M/H^3\to1$. These phases therefore have no
common modulus of continuity for their third derivatives. This is
why their lower bound does not contradict uniformity for compact
$C^3$ families in Theorem~\ref{thm:two-scale}.

There is also a quantitative obstruction even on families with a
common H\"older bound. Fix $0<\alpha\le1$ and $K>0$. For every
sufficiently large $M$ there exists a smooth phase $F_M\in\mathcal
F_3(a,b)$ with $[F_M''']_{C^{0,\alpha}}\le K$ such that
\[
 |S_M(F_M)|\gg_{a,b,\alpha,K} M^{1/2+1/(3+\alpha)} .
\]
Indeed in the construction at $\lambda=1/M$ take instead
$H=\lceil M^{(1+\alpha)/(3+\alpha)}\rceil$. The third derivative
of the rescaled bump sum has supremum $O(cM/H^3)$ and Lipschitz
constant $O(cM^2/H^4)$, also across tile boundaries by disjoint
smooth support. Interpolating the sup and Lipschitz difference bounds
gives a H\"older seminorm $O(c M^{1+\alpha}/H^{3+\alpha})=O(c)$.
The cubic background has constant third derivative. Choose $c>0$
for the prescribed band and $K$; the same common twists and signs
give $\gg cM/\sqrt H$ as claimed. These phases vary with $M$ and
do not give a matching upper rate.

An explicit $C^3$ choice fixes the size of the perturbation.
For the band $[\lambda,3\lambda]$, take $w(t)=\sin^4(\pi t)$ on
$[0,1]$ and zero elsewhere, $c=1/(256\pi^2)$, and the tiles starting at
$1+(j-1)H$, $1\le j\le\lfloor(M-1)/H\rfloor$.
The derivatives of $w$ through order three are bounded by $(4\pi)^d$.
The first three derivatives of arcsine on $[0,1/2]$ have bounds $2,2,8$,
so the third derivative of the perturbation in
\eqref{eq:arcsine-phases} has modulus at most
\[
 \frac{7c(4\pi)^3}{2\pi H^3}=224\pi^2cH^{-3}\le\lambda.
\]
There are at least $H/4$ integer sites in the middle half of a tile,
where $w_j\ge1/4$, so $D_j\ge H/64$. With $M\ge4H$ the number of
tiles is at least $M/(2H)$. The same calculation gives the concrete
bound
\begin{equation}\label{eq:explicit-lower}
 \left|\sum_{n=1}^M e(f(n))\right|
       \ge\frac{c}{16\pi}M\lambda^{1/6}.
\end{equation}
The smooth bump used above gives a smooth phase with a band-dependent
positive constant.

We use the following standard form of the second derivative estimate.
If $g\in C^2$ on an interval of length $L$ and
$d\le |g''|\le Cd$, then
\begin{equation}\label{eq:second-test}
 \left|\sum e(g(n))\right|\ll_C L\sqrt d+d^{-1/2}.
\end{equation}
For $d$ small, remove the intervals on which the monotone function $g'$
is within $\sqrt d$ of an integer. There are $O_C(1+Ld)$ such intervals;
each contains $O_C(1+d^{-1/2})$ integer sites. The first derivative
estimate on each remaining interval costs $O(d^{-1/2})$. This proves
\eqref{eq:second-test}; for $d$ bounded below, the trivial bound suffices.
Weights of bounded variation are allowed by partial summation.

\begin{proof}[The upper bound and the rescaling in Theorem~\ref{thm:sharp}]
Use translated Cauchy with shifts up to
$H=\lfloor\lambda^{-1/3}\rfloor$. The second derivative of
$f(x+h)-f(x)$ lies in $[ah\lambda,bh\lambda]$. Applying
\eqref{eq:second-test} to each correlation gives
\[
 \left|\sum_{n=1}^M e(f(n))\right|^2
 \ll_{a,b}\frac{M^2}{H}
       +M^2\sqrt{H\lambda}+\frac{M}{\sqrt{H\lambda}}
 \ll_{a,b}M^2\lambda^{1/3}
\]
when $M\ge\lambda^{-2/3}$, and in particular in the stated range.
For \eqref{eq:band-extremum}, take $\lambda=1/M$ and
$F(t)=M^{-2}f(Mt)$. Then $F'''(t)=Mf'''(Mt)$ lies in $[a,b]$.
\end{proof}

\begin{corollary}[The extremum at all lengths]\label{cor:all-lengths}
For fixed $0<a<b$, every sufficiently small $\lambda>0$, and every
positive integer $M$,
\[
 \sup_{a\lambda\le f'''\le b\lambda}
 \left|\sum_{n=1}^M e(f(n))\right|
 \asymp_{a,b}
 \min\{M,\ M\lambda^{1/6}+\lambda^{-1/3}\}.
\]
The lower bound holds with smooth phases on $[0,M]$.
\end{corollary}
\begin{proof}
The upper bound combines the trivial estimate with the
Gritsenko--Sargos bound in \cite[\S1.1, (1.2)--(1.3)]{RobertSargos2003}.
In its short-sum range use (1.3); beyond $M\ge\lambda^{-2/3}$ the
other two terms of (1.2) are already $O(M\lambda^{1/6})$.

For the short-scale lower bound take $f_0(x)=(a+b)\lambda x^3/12$
and $L=\lfloor c\min(M,\lambda^{-1/3})\rfloor$, with a fixed
$c=c(a,b)>0$ small enough that $|f_0(n)|\le1/8$ on $1\le n\le L$.
For $L\ge2$, average the \emph{complete} sum with phase $f_0(n)+vn$
against the Fej\'er kernel of order $L$ on $0\le v\le1$.
Its coefficients are $(1-|n|/L)_+$, it is nonnegative, and its
integral is one. The real part of the resulting weighted sum is
$\gg L$, so some complete sum has modulus $\gg L$.
For bounded $\min(M,\lambda^{-1/3})$, averaging the squared modulus
over $v$ instead gives at least $\sqrt{M}$ for some $v$.
Thus the supremum is $\gg\min(M,\lambda^{-1/3})$.
Above $4\lceil\lambda^{-1/3}\rceil$, combine this with the
length-dependent lower bound of Theorem~\ref{thm:sharp}; below that
length the short-scale bound suffices. The short-scale mechanism is
coherence of a cubic near its stationary point, not a new upper estimate.
\end{proof}

\begin{corollary}\label{cor:kth}
For every fixed integer $k\ge3$, all sufficiently small $\lambda>0$,
and every integer $M\ge4\lceil\lambda^{-1/k}\rceil$, there is a smooth
real phase satisfying
\[
 \lambda\le f^{(k)}\le3\lambda,
 \qquad \left|\sum_{n=1}^M e(f(n))\right|
                  \gg_kM\lambda^{1/(2k)}.
\]
Thus a uniform single-$k$th-derivative bound $O(M\lambda^\theta)$,
valid above any prescribed fixed power threshold for the length, requires
$\theta\le1/(2k)$.
\end{corollary}

\begin{proof}
Use $2\lambda x^k/k!$ for the base phase and
$H=\lceil\lambda^{-1/k}\rceil$ for the tile length.
The free linear and quadratic terms do not affect the $k$th derivative.
The moment calculation is unchanged, and the added derivative costs
$C_{k,w}cH^{-k}$. A fixed small $c$ gives the claimed band. The
obstruction to a larger exponent follows by taking lengths above the
specified threshold and letting $\lambda$ tend to zero.
\end{proof}

This obstruction alone does not determine the optimal derivative test for
$k\ge4$. For example, at $k=4$ it excludes exponents above $1/8$;
it neither proves nor contradicts the proposed upper exponent $1/12$
in \cite[author manuscript, \S13.2]{Robert2016}.

\begin{proposition}[Shrinking neighborhoods]\label{prop:shrinking}
There are absolute constants $C,c>0$ such that, for all sufficiently
large integers $M$, $C/M\le d\le1$ and all real
$F_0\in C^3([0,1])$,
\[
 \sup_{\|F-F_0\|_{C^3}\le d}|S_M(F)|
 \ge c\max\!\left\{\sqrt M,          \min\!\left(M^{5/6}d^{1/6},
                    M\sqrt{d/\log(2M)}\right)\right\}.
\]
The maximizing candidates may differ with $M$. If $F_0$ is in a
strict third-derivative band, a sufficiently small ball stays in
that band. No matching upper estimate in $d$ is asserted.
\end{proposition}
\begin{proof}
Take $H=\lceil(M/d)^{1/3}\rceil$ and the tiles and bumps of
\eqref{eq:arcsine-phases}. Use the base
$M^2 F_0(x/M)+Ux+Vx^2$ with $U$ uniform modulo one. Take $V$
with smooth probability density $\rho^{-1}\chi(v/\rho)$,
where $\chi$ is supported in $(0,1)$ and $\rho=c_0d$ with
$c_0$ small and fixed. For arbitrary coefficients of modulus at
most one on a tile, the fourth moment over $U,V$ is
\[
 O\bigl(H^2+(H/\rho)\log(2H)\bigr).
\]
Indeed the common linear twist forces equal sums of the two indices.
Write the four as $n,n-i-j,n-i,n-j$; their signed sum of squares
is $2ij$. This is the quadratic case of the factorization used by
Dendrinos, Hughes and Vitturi to count four-variable inhomogeneous
solutions \cite[\S4, Lemma~5 and (18)]{DHV2022}. Here we keep the
product inside the local averaging kernel rather than estimate each
nonzero right-hand side separately. The terms with $ij=0$ cost
$O(H^2)$. Fourier decay of
$\chi$ bounds the others by
\[
 O\!\left(H\sum_{1\le i,j\le H}(1+\rho ij)^{-2}\right)
 \ll (H/\rho)\log(2H),
\]
using $\sum_{j\ge1}(1+\rho ij)^{-2}\le1/(\rho i)$.
The second moment on each bump is still $\gg H$. Thus one common
$(U,V)$ and the signed projection give, after the exact arcsine
subtraction, a complete sum of size
$\gg \min(M/\sqrt H,M\sqrt{\rho/\log(2H)})$.

Upon returning to $[0,1]$, the twists are $Ut/M+Vt^2$ and the
added bumps have derivative bounds $O_j(c_1 M^{j-2}H^{-j})$ for
$0\le j\le3$, where $c_1$ is the fixed small coefficient inside
arcsine. In particular $M/H^3\le d$. By making $c_0,c_1$ small
and $C$ large all three perturbations together stay inside the
actual $C^3$ ball; $H=o(M)$ uniformly in the stated range.
Separately, the linear twist alone has mean square $M$ over $U$,
and the associated $C^3$ cost is $O(1/M)$. Taking the better of
the two bounds proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:category}]
Fix an open ball about $F_0$ whose closure is contained in
$\mathcal U(a,b)$. In the construction above use
$M^2F_0(x/M)$ as the base phase, $H=\lceil M^{1/3}\rceil$, and take
$V$ uniform only on $[0,\rho]$, with $\rho>0$ fixed and small.
Lemma~\ref{lem:local-moments} still gives a lower bound
$\gg\sqrt{\rho H}$ for the expected local magnitude.
After rescaling to $[0,1]$, the perturbing polynomials are
$Ut/M+Vt^2$. Their $C^3$ costs are $O(M^{-1})$ and $O(\rho)$.
The $d$th derivative of the rescaled arcsine perturbation, for
$0\le d\le3$, costs at most
\[
 C_dcM^{d-2}H^{-d}\le C_dc.
\]
Choose $\rho$ and then $c$ small enough for the given ball. For every
sufficiently large $M$ the construction produces a function in that
ball with $|S_M(F)|\ge c_0M^{5/6}$, where $c_0>0$ depends on the ball.

For positive integers $J,L$, the set
\[
 \bigcup_{M\ge J}
       \{F\in\mathcal U(a,b):|S_M(F)|>L\omega_M M^{5/6}\}
\]
is open, since $S_M$ is continuous in $F$, and dense by the preceding
construction and $\omega_M\to0$. The open subset
$\mathcal U(a,b)$ of the Banach space $C^3([0,1],\mathbb R)$ is a
Baire space. Intersecting these open dense sets over $J,L$ proves
\eqref{eq:category}.
\end{proof}

\section{Cancellation in homogeneous lattice sums}\label{sec:lattice}

The auxiliary sum arising from differencing has a phase homogeneous of
degree one in two integer variables. We shall average a local quadratic
approximation over unimodular lattices. Keeping the supremum over
characters inside the lattice estimate is what permits the lower-degree
coefficients of the original phase to vary.

\subsection{A compact lattice average}

Let $X=\mathrm{SL}_2(\mathbb R)/\mathrm{SL}_2(\mathbb Z)$ be the space
of oriented unimodular lattices, and let $\mu$ be invariant volume, with
the normalization fixed below. Write $\ell(\Lambda)$ for the length of
a shortest nonzero vector of $\Lambda$. For fixed $C$ and $R\ge1$,
\begin{equation}\label{eq:lattice-count}
 \#\{(s,z)\in\Lambda:|s|\le C,\ |z|\le CR\}
       \ll_C R\bigl(1+\ell(\Lambda)^{-1}\bigr).
\end{equation}
To see this, choose a shortest primitive vector. Parallel lattice lines
in its direction are separated by $1/\ell$. Each unit square meets
$O(1+\ell)$ such lines and contains $O(1+1/\ell)$ points on each.
An area pigeonhole argument gives $\ell\ll1$. Covering the rectangle
by $O_C(R)$ unit squares proves \eqref{eq:lattice-count}.

For $W\in C_c^\infty((0,\infty)\times\mathbb R)$ and $b\ne0$, set
\[
 D_R(\Lambda)=\sup_{\xi\in\mathbb R^2}
 \left|\sum_{(s,z)\in\Lambda}W(s,z/R)
              e\bigl(bz^2/s+\xi\cdot(s,z)\bigr)\right|.
\]

\begin{lemma}\label{lem:lattice-average}
For every compact subset $\mathcal K\subset X$,
\begin{equation}\label{eq:lattice-fourth}
             \int_{\mathcal K}D_R(\Lambda)^4\,d\mu(\Lambda)=o(R^4).
\end{equation}
For smooth $W$, more precisely, this integral is
$O_{\mathcal K,b,W}(R^{7/2})$. For continuous $W$ with support in
a fixed compact set $E\subset(0,\infty)\times\mathbb R$, write
$\omega_W$ for the modulus of continuity of its zero extension.
Then
\[
 R^{-4}\int_{\mathcal K}D_R^4\,d\mu
 \ll_{\mathcal K,b,E} R^{-1/2}\|W\|_\infty^4
                         +\omega_W(R^{-1/2})^4 .
\]
\end{lemma}

\begin{proof}
Write the sum in any lattice basis as a trigonometric polynomial on the
character torus $\mathbb R^2/\Lambda^*$. Its square has frequencies in
the sumset of the original support, which has $O_{\mathcal K,W}(R)$
points by \eqref{eq:lattice-count}. Cauchy's inequality and Parseval
therefore give
\begin{equation}\label{eq:character-supremum}
 \begin{gathered}
 D_R(\Lambda)^4\ll_{\mathcal K,W}R\,J_R(\Lambda),\\
 J_R(\Lambda)=\int_{\mathbb R^2/\Lambda^*}
 \left|\sum_{(s,z)\in\Lambda}W(s,z/R)e(bz^2/s+\xi\cdot(s,z))\right|^4d\xi.
 \end{gathered}
\end{equation}
The torus measure is normalized to have mass one. In particular,
$J_R\ge0$; no optimizer has been replaced by a random character.

Expand $J_R$. Its terms are indexed by three lattice points
$x_i=(s_i,z_i)$, with $x_4=x_1+x_2-x_3$. Put
$\varepsilon=(1,1,-1,-1)$. The phase is
$b\sum_i\varepsilon_i z_i^2/s_i$.
Choose a compact $\mathcal K'$ containing
$\operatorname{diag}(t^{-1},t)\mathcal K$ for $1\le t\le2$.
Invariance and nonnegativity give
\[
 \int_{\mathcal K}J_R\,d\mu
 \le\int_{\mathcal K'}\int_1^2
       J_R(\operatorname{diag}(t,t^{-1})\Lambda)\,dt\,d\mu(\Lambda).
\]
In each resulting term put $y_i=z_i/R$. All occurring $s_i,y_i$
lie in fixed compact sets and the $s_i$ are bounded away from zero.
The $t$ phase is
\[
 bR^2t^{-3}\Psi,
 \qquad \Psi=\sum_{i=1}^4\varepsilon_i y_i^2/s_i.
\]
On $|\Psi|>\delta$, integration by parts, including its endpoint
terms, bounds the $t$ integral by $O_{b,W}(\delta^{-1}R^{-2})$.
There are $O_{\mathcal K',W}(R^3)$ triples, so this part is $o(R^3)$
for fixed $\delta$.

We estimate the near-resonant triples by the geometry of their scaled
lattice cells. At fixed $s_i$ put $S=s_1+s_2=s_3+s_4$,
$Y=y_1+y_2=y_3+y_4$ and
\[
 A=(s_2y_1-s_1y_2)/\sqrt{s_1s_2},\qquad
 B=(s_4y_3-s_3y_4)/\sqrt{s_3s_4}.
\]
The variance identity gives $S\Psi=(A-B)(A+B)$. The absolute Jacobian
of $(y_1,y_2,y_3)\mapsto(Y,A,B)$ is $S^2/\sqrt{s_1s_2s_3s_4}$,
bounded above and below on a fixed enlargement of the support on
which all four $s_i$ stay positive. In these coordinates the volume
where $|\Psi|\le\delta$ is $O(\delta\log(2/\delta))$, by integrating
$\min(C,C\delta/|A-B|)$ on a bounded interval.

More precisely, the $r$-neighborhood of this compact near-resonant
set, in the three planar variables, has volume
\begin{equation}\label{eq:tubular-three}
 O\bigl(\delta\log(2/\delta)+r\bigr)\qquad
 (0<\delta<1/2,\ 0<r<r_1)
\end{equation}
for some fixed $r_1>0$. Indeed the two factors $A-B,A+B$ are Lipschitz
on the enlargement, including variation of the $s_i$ and the derived
fourth point. At a point of this neighborhood, either one factor is
$O(r)$, or both exceed twice their maximum changes. In the second
case their product is still $O(\delta)$; the first case consists of
two strips of total volume $O(r)$. This proves \eqref{eq:tubular-three}
by the same Jacobian, without enlarging $\delta$ inside the logarithm.

Writing
\[
 \Delta_R(s,z)=(s,z/R),\quad
 a_R=\operatorname{diag}(\sqrt R,1/\sqrt R),\quad
 \Delta_R\Lambda=R^{-1/2}a_R\Lambda ,
\]
we can estimate the mean grid spacing.
A unimodular planar lattice $L$ has a fundamental parallelogram of
diameter $O(1/\ell(L))$: complete a shortest primitive vector to a
basis and reduce the second vector along the first. Its transverse
component has length $1/\ell(L)$ and its longitudinal component
has length at most $\ell(L)/2$, with $\ell(L)\ll1$.
Thus a fundamental cell for $\Delta_R\Lambda$ has diameter at most
$r(\Lambda)=C R^{-1/2}/\ell(a_R\Lambda)$. Its mean obeys
\[
 \int_{\mathcal K'}r(\Lambda)\,d\mu(\Lambda)\ll R^{-1/2}.
\]
In fact Siegel's mean value formula \cite{SiegelMean}, applied to
a disk, bounds $\mu\{\ell(L)<v\}\ll v^2$; hence
$\int_X\ell(L)^{-1}\,d\mu(L)<\infty$. Haar invariance absorbs
$a_R$. Only this first inverse moment is used.

Translate the product of three such cells by the near-resonant triples.
The cells have disjoint interiors and volume $R^{-3}$, so when
$\sqrt3\,r(\Lambda)<r_1$ the normalized count is bounded by
\eqref{eq:tubular-three} with $r=\sqrt3\,r(\Lambda)$.
For the other lattices the original compact point bound
\eqref{eq:lattice-count} gives $O(1)$ after normalization; their
measure is $O(R^{-1/2})$ by the mean diameter bound.
Taking $\delta=R^{-1}$ for $R\ge3$, the near and nonresonant
contributions to $R^{-3}\int_{\mathcal K}J_R\,d\mu$ together are
\[
 O_{\mathcal K,b,W}\bigl(\delta\log(2/\delta)+R^{-1/2}
                                      +R^{-2}\delta^{-1}\bigr)
       =O_{\mathcal K,b,W}(R^{-1/2}).
\]
Equation~\eqref{eq:character-supremum} gives the claimed fourth
moment. No independence between the three vectors in one lattice is
needed. The estimate is for a compact Haar average, not a rate for the
subsequent $C^3$ phase theorem.

Mollify a continuous $W$ at radius $R^{-1/2}$. For large $R$ the
result $W_0$ has fixed positive compact support, supremum at most
$M=\|W\|_\infty$, and gradient $O(R^{1/2}M)$. The near cost is
$O(M^4R^{-1/2})$. With $\delta=R^{-1}$ the far integral
differentiates at most one of four weights, so its normalized cost
is $O_{\mathcal K,b,E}(R^{-1}(1+R^{1/2})M^4)$, including endpoints.
By \eqref{eq:lattice-count} the change in the character supremum is
$O_{\mathcal K,E}(R\omega_W(R^{-1/2}))$. The triangle inequality
before taking fourth powers proves the modulus bound; bounded $R$
follows directly from the point count.
\end{proof}

\subsection{The slope and the lattice shape}

For $H\ge1$ and $\theta\in\mathbb R$, define
\[
 \Lambda_H(\theta)=
 \{(h/H,H(j-\theta h)):h,j\in\mathbb Z\}.
\]
This is periodic in $\theta$ with period one. In matrix coordinates
it is the lattice with basis columns $(1/H,-H\theta)$ and $(0,H)$.
Varying $\theta$ traverses a closed expanding horocycle (up to the
left/right quotient convention); its equidistribution belongs to the
classical theory of periodic horocycles \cite{Sarnak}. We give the
slope-marked statement and its cusp estimate together because the
next step needs uniform integrability, not only convergence of bounded
tests.

\begin{lemma}\label{lem:slope-distribution}
As $H\to\infty$, the pair $(\theta,\Lambda_H(\theta))$, with
Lebesgue measure on any fixed bounded slope interval, converges against
continuous tests compactly supported in the lattice variable to the
product of Lebesgue measure and invariant volume. Moreover, on every
fixed bounded slope interval,
\begin{equation}\label{eq:cusp-probability}
 |\{\theta:\ell(\Lambda_H(\theta))<\delta\}|\ll\delta^2
 \qquad(0<\delta<1/2)
\end{equation}
uniformly in $H\ge1$.
\end{lemma}

\begin{proof}
Use matrix charts with columns
$(x,z),(y,(1+yz)/x)$, where $x>0$ is bounded away from zero.
Every lattice has a basis of this type, after exchanging and changing
signs of vectors if necessary. Basis neighborhoods can be chosen
injective in $X$: only finitely many integral changes of basis connect
two given compact matrix sets. A partition of unity on a compact test
support reduces the assertion to smooth functions $A(x,y,z)$ summed
over the ordered oriented bases, multiplied by a smooth periodic slope
test $\rho$. Periodizing the slope test is legitimate by the exact
periodicity just noted.

A basis of $\Lambda_H(\theta)$ in such a chart has
\[
 x=p/H,\quad y=q/H,\quad z=H(a-p\theta),\quad pb-qa=1.
\]
Here $p>0$, $(p,q)=1$, $p\asymp H$ and $|q|\ll H$ on the chart.
The congruence is $a\equiv-\overline q\pmod p$. Integrating the
basis sum over one slope period gives exactly
\begin{equation}\label{eq:basis-integral}
 \sum_{p>0}\sum_{(p,q)=1}\frac1{Hp}
 \int A(p/H,q/H,z)
       \rho\bigl(-\overline q/p-z/(Hp)\bigr)\,dz.
\end{equation}
The different lifts $(a,b)\mapsto(a+mp,b+mq)$ cover the vertical
$z$ line once, apart from endpoints. The shift $z/(Hp)$ can be removed
with an error tending to zero.

We give an elementary bound for the nonconstant Fourier modes of
$\rho$. For a modulus $p$, let
\[
 K_p(A,B)=\sum_{\substack{u\bmod p\\ (u,p)=1}}e((Au+B\overline u)/p).
\]
Orthogonality in $A,B$ gives
\begin{equation}\label{eq:kloosterman-fourth}
 \sum_{A,B\bmod p}|K_p(A,B)|^4\le2p^4d_3(p),
\end{equation}
where $d_3(p)$ counts ordered factorizations of $p$ into three positive
integers. In fact, the contributing unit quadruples have
$w=u+v-r$ and
$p\mid(u+v)(u-r)(v-r)$. The linear map from $(u,v,r)$ to these
three factors has determinant of magnitude two, and hence kernel size
at most two modulo $p$. For any triple of factors with product divisible by $p$, allocate
the prime valuations of $p$ among them: there is a factorization
$p=d_1d_2d_3$ with $d_i$ dividing the $i$th factor. A fixed
factorization allows $(p/d_1)(p/d_2)(p/d_3)=p^2$ residue triples,
so the number of possible images is at most $p^2d_3(p)$.
The orthogonality factor is $p^2$, proving
\eqref{eq:kloosterman-fourth}, including even and composite moduli.

If $(A,B,p)=1$, the action $(A,B)\mapsto(At,Bt^{-1})$ of units
has a free orbit of size $\phi(p)$ and preserves $K_p(A,B)$.
At every prime dividing $p$, at least one of $A,B$ is a unit, which
proves freeness. Since $\phi(p)\ge p/d_2(p)$,
\eqref{eq:kloosterman-fourth} gives
$K_p(A,B)\ll_\epsilon p^{3/4+\epsilon}$ for primitive pairs.
If $B$ is a fixed nonzero integer, a common divisor of $A,B,p$ is
bounded in terms of $B$; reduction to the smaller modulus costs at
most that divisor. The same bound then holds with a constant depending
on $B$.

For a fixed nonzero slope mode $l$, complete the smooth $q$ weight in
\eqref{eq:basis-integral} modulo $p$. Its Fourier coefficients in
$q/p$ are uniformly summable, and its modes give $K_p(j,-l)$.
The resulting $q$ sum is $O_{l,\epsilon}(p^{3/4+\epsilon})$.
After multiplication by $1/(Hp)$ and summation over $p\asymp H$,
this tends to zero. Uniform approximation handles the Fourier tail of
$\rho$.

For the constant mode, M\"obius inversion on $(p,q)=1$ and Riemann
summation give the limit
\[
 \frac{\int_0^1\rho(\theta)\,d\theta}{\zeta(2)}
       \int A(x,y,z)\,\frac{dx\,dy\,dz}{x}.
\]
The divisor-$d$ terms are dominated by $O(d^{-2})$, since both
horizontal counts are $O(H/d)$ on the chart. The displayed matrix
measure is invariant: it is four-dimensional Lebesgue measure
disintegrated on determinant one, solving for the fourth entry.
This fixes the normalization of $\mu$ and proves the joint limit.
Ordinary approximation treats the endpoints of the slope interval.

For the last assertion, a vector shorter than $\delta$ must have
$1\le|h|\le H\delta$ and
$\|h\theta\|<\delta/H$. A vector with $h=0$ cannot be that short.
Sum the measures of these events on a bounded covering by unit slope
intervals to obtain \eqref{eq:cusp-probability}.
\end{proof}

The same derivation supplies an elementary error bound for a fixed
smooth matrix-chart test $A$ and a fixed smooth one-periodic slope
test $\rho$:
\[
  \text{error in the joint average}\ll_{A,\rho,\epsilon}
                      H^{-1/4+\epsilon}.
\]
In fact reduction by $g=(j,l,p)$ in a nonzero slope mode gives
$|K_p(j,-l)|\ll_\epsilon p^{3/4+\epsilon}g^{1/4}
\le p^{3/4+\epsilon}|l|^{1/4}$ by the preceding fourth-moment
argument. The $q/p$ Fourier coefficients of the smooth chart
weight have bounded absolute sum, and
$\sum_{l\ne0}|\widehat\rho(l)||l|^{1/4}<\infty$.
Removing $z/(Hp)$ costs $O(H^{-2})$. For the constant mode, write
the chart integral as $H^{-2}\sum_{(p,q)=1}\Phi(p/H,q/H)$
with $\Phi(x,y)=x^{-1}\int A(x,y,z)\,dz$. After M\"obius
inversion, the Riemann sum on mesh $d/H$ has counting error
$O_\Phi(1+H/d)$, for $d\ll H$. The resulting error is
$O_\Phi(\log(2H)/H)$, including the tail of
$\sum_d\mu(d)/d^2$. This chart estimate is classical in spirit
and concerns smooth fixed tests; it gives no universal rate in
the fixed-phase theorem for merely $C^3$ phases.

An integration of \eqref{eq:cusp-probability} shows that
\begin{equation}\label{eq:cusp-cost}
 \int_{\ell(\Lambda_H(\theta))<\delta}
          (1+\ell(\Lambda_H(\theta))^{-1})\,d\theta\ll\delta.
\end{equation}
The same estimate holds for the limiting volume. The use of the
first rather than the second inverse power is essential here. Indeed,
over one full slope period and for $0<\delta<1/2$, no two different
primitive directions can have length below $\delta$ in a unimodular
lattice. For $H\delta\ge2$, integrating the inverse squared length
over the disjoint cusp intervals about the reduced rationals gives
\[
 \begin{aligned}
 \int_{\substack{\ell(\Lambda_H(\theta))<\delta\\0\le\theta<1}}
        \ell(\Lambda_H(\theta))^{-2}\,d\theta
  &=2\sum_{1\le h<H\delta}\frac{\phi(h)}{h^2}
                     \arccos\frac h{H\delta}\\
  &=\frac{6}{\pi}\log(H\delta)+O(1).
 \end{aligned}
\]
For the identity use $v=H(j-h\theta)$ at a reduced fraction $j/h$;
the squared length is $(h/H)^2+v^2$. For the last equality,
$|\arccos x-\pi/2|\le\pi x/2$ and
$\sum_{h\le y}\phi(h)/h^2=\log(y)/\zeta(2)+O(1)$ by M\"obius
inversion. For comparison, the fourth inverse moment on the same cusp is
\[
 \int_{\ell<\delta}\ell^{-4}\,d\theta
  =\frac{\pi}{2}\frac{\zeta(3)}{\zeta(4)}H^2+O(\delta^{-2}).
\]
Indeed, writing $A=H\delta$ gives the exact integral
\[
 2H^2\sum_{h<A}\phi(h)h^{-4}
 \int_0^{\sqrt{(A/h)^2-1}}(1+u^2)^{-2}\,du .
\]
Extending the inner
integral to infinity costs $O(\min(1,(h/A)^3))$ per summand and
the omitted $h\ge A$ tail is $O(A^{-2})$ before multiplication
by $H^2$. Now $\int_0^\infty(1+u^2)^{-2}du=\pi/4$ and
$\sum_h\phi(h)h^{-4}=\zeta(3)/\zeta(4)$.
Thus the compact truncation before the fourth-moment
argument cannot be dispensed with simply by squaring the point count.
The complement of this cusp lies in a compact set: choose a shortest primitive vector and reduce
a second basis vector along it; its transverse component has length
$1/\ell$.

\subsection{Rectangular sums and arbitrary slope translations}

\begin{proposition}\label{prop:homogeneous}
Let $G\in C^2(\mathcal I)$ on an interval and assume that $|G''|$ is
bounded below by a positive constant. Let $B(s,x)$ be continuous and
compactly supported with $s>0$ and $x$ in the interior of $\mathcal I$.
As $H,J\to\infty$, put $K=HJ$. Then
\begin{equation}\label{eq:homogeneous}
 \sum_{h,j\in\mathbb Z}
 B\left(\frac hH,\frac{(j-\nu h)H}{hJ}\right)
 e\left(K^2\frac hH
        G\left(\frac{(j-\nu h)H}{hJ}\right)+\alpha h+\beta j\right)
       =o(K)
\end{equation}
uniformly in $\nu,\alpha,\beta\in\mathbb R$. The summand is zero
unless $h>0$. The result is uniform for convergent $C^2$ families of
$G$ with a common nonzero curvature bound and uniformly convergent
continuous amplitudes on a common compact support.
\end{proposition}

\begin{proof}
First suppose that $J/H$ is bounded below. Choose
$\omega\in C_c^\infty(\mathbb R)$ of integral one and insert
\[
 \frac KR\int\omega\left(\frac K R(x-\theta)\right)d\theta=1,
 \qquad x=\frac{(j-\nu h)H}{hJ},
\]
where $R$ is fixed for now. Put
\[
 s=h/H,\qquad z=H\bigl(j-(\nu+\theta J/H)h\bigr).
\]
Then $(s,z)\in\Lambda_H(\nu+\theta J/H)$ and
$x=\theta+z/(Ks)$. Taylor's formula, uniformly on the localized
support, gives
\begin{equation}\label{eq:local-action}
 K^2sG(x)=K^2sG(\theta)+KzG'(\theta)
                 +\frac12G''(\theta)z^2/s+o_R(1).
\end{equation}
The first two terms and $\alpha h+\beta j$ form a character on the
local lattice. The amplitude may be replaced by $B(s,\theta)$ with
uniform error tending to zero. After division by $K$, taking the
absolute value inside the slope integral bounds the sum by an integral
of $D_R/R$, with
$W(s,y)=B(s,\theta)\omega(y/s)$ and $b=G''(\theta)/2$.

Truncate the cusp using \eqref{eq:cusp-cost}. If $J/H$ remains in a
compact subset of $(0,\infty)$, pass to a subsequence on which this
ratio and $\nu\pmod1$ converge and apply
Lemma~\ref{lem:slope-distribution}. The change of slope variable has
bounded scale. For $J/H\to\infty$, divide the slope range into its
complete lattice periods. Freeze the macroscopic amplitude and curvature
at the beginning of each period. Uniform continuity makes this error
tend to zero, and the one-period limit followed by Riemann summation
gives the same product limit. The two incomplete end periods cost
$O(H/J)$ on compact lattice sets; covering with complete periods also
preserves the cusp estimate.

For fixed $R$, the character supremum is continuous on compact basis
charts. In one such chart only finitely many integer basis coordinates
occur, and the maximum is taken on a fixed two-torus. It is therefore
legitimate to use the joint distribution with this test. On the fixed
compact set, Lemma~\ref{lem:lattice-average} and H\"older give an
average $D_R=o(R)$ at each limiting slope. Equation
\eqref{eq:lattice-count} supplies domination in the slope variable.
Let $H,J\to\infty$ first, then $R\to\infty$, and finally remove the
cusp cutoff. This proves the proposition when $J/H$ is bounded below.
The same order of limits handles convergent families: the large linear
terms in \eqref{eq:local-action} are absorbed as characters before any
coefficient is replaced by its limit.

It remains to treat $J<H$ with arbitrary $\nu$. By Dirichlet
approximation choose a coprime pair $p,q$ satisfying
\[
 1\le q\le Q=\lceil\sqrt{H/J}\rceil,
 \qquad |q\nu-p|\le Q^{-1}.
\]
Choose integers $c,d$ with $-pc-qd=1$, and make the integral change
of variables
\[
 h'=qj-ph,\qquad j'=dh+cj.
\]
For the old real coordinates $s=h/H$, $t=(j-\nu h)/J$, define
\[
 \begin{gathered}
 w=(H(q\nu-p),Jq),\qquad z_0=(H(d+c\nu),Jc),\\
 H'=|w|,\qquad J'=K/H',\qquad
 \nu'=(z_0\cdot w)/|w|^2.
 \end{gathered}
\]
The two rows $w,z_0$ have determinant $K$. Consequently
\[
 s'=h'/H',\qquad t'=(j'-\nu'h')/J'
\]
are obtained from $s,t$ by an orientation-preserving orthogonal change
of coordinates. Also
$J\le H'\ll\sqrt K$ and $J'\gg H'$, so both new scales tend to
infinity. The integer change is bijective and carries a character to a
character.

Pass to a subsequence on which the rotation converges. Remove
$|s'|\le2\epsilon$ by a smooth cutoff. The number of points discarded
is
\[
 O(\epsilon K+J'+H'+1),
\]
including the column $h'=0$; its normalized cost is $O(\epsilon)+o(1)$.
On the negative part change both new indices to their negatives.
On the positive part put $x=t'/s'$ and write
\[
 s=s'(A+B_1x),\qquad t=s'(C+Dx),\qquad AD-B_1C=1.
\]
The old phase becomes $s'G_1(x)$, where
\[
 G_1(x)=(A+B_1x)G\left(\frac{C+Dx}{A+B_1x}\right),
 \qquad
 G_1''(x)=\frac{G''((C+Dx)/(A+B_1x))}{(A+B_1x)^3}.
\]
On the remaining support, $A+B_1x=s/s'$ is bounded above and below
by positive constants depending on $\epsilon$. A finite partition
into slightly enlarged slope intervals gives common compact supports,
convergent amplitudes and convergent $C^2$ phases with nonzero curvature.
Apply the case $J'\gg H'$ already proved, then let
$\epsilon\downarrow0$. Every subsequence admits this argument, which
proves the stated uniform conclusion.
\end{proof}

\section{Centered differencing and fixed phases}\label{sec:fixed}

We prove the two-parameter form first. Theorem~\ref{thm:fixed} is its
specialization at $T=N^2$, after translating the unit interval.

\begin{theorem}\label{thm:two-scale}
Let $F\in C^3([1,2],\mathbb R)$ and suppose that $|F'''|$ is bounded
below by a positive constant. If
\begin{equation}\label{eq:two-scale-range}
 N\to\infty,\qquad T/N^{3/2}\to\infty,
                    \qquad T/N^3\to0,
\end{equation}
then
\begin{equation}\label{eq:two-scale-conclusion}
 \sup_{u,v\in\mathbb R}\ \sup_{I\subseteq[N,2N]}
 \left|\sum_{n\in I\cap\mathbb Z}e(TF(n/N)+un+vn^2)\right|
                 =o_F(\sqrt N\,T^{1/6}).
\end{equation}
The convergence is uniform on compact $C^3$ families with a common
positive lower bound for $|F'''|$.
\end{theorem}

Both endpoint restrictions are necessary in this generality. At $T=N^3$
choose $F(x)=x^3$ and $u=v=0$: all summands equal one, and the comparison
scale is $N$. At $T=N^{3/2}$ take $F(x)=2x^{3/2}/(3\sqrt{3})$.
The dyadic sum then has magnitude $\asymp N^{3/4}$ by
\cite[author manuscript, Lemma~7]{Robert2016}, exactly the comparison
scale there. The same normalized $3/2$-power example occurs earlier
in \cite[pp.~235--236, remark after Lemma~12]{Liu2007}. Indeed, for
$f(n)=2n^{3/2}/(3\sqrt3)$ the dual point is $n_m=3m^2$,
$f(n_m)-mn_m=-m^3$, and $f''(n_m)=1/(6m)$. The transform in
\cite[Lemma~4]{Liu2007} therefore adds terms of one phase, of
magnitude $\sqrt{6m}$, for $\sqrt{N/3}<m<\sqrt{2N/3}$. Its error
is $O(N^{1/4})$ (use its $R\asymp\sqrt N$ and $U\asymp N$);
partial summation gives the nonzero leading coefficient
$e(1/8)(2\sqrt6/3^{7/4})(2^{3/4}-1)$ of $N^{3/4}$. These are
fixed smooth phases, not extremizers that vary with $N$.

\begin{proof}
The sign of the continuous nonvanishing derivative is constant.
Conjugating the sum if necessary, assume $F'''>0$. Set
\begin{equation}\label{eq:three-scales}
 K=T^{1/3},\qquad H=N/K,\qquad J=K^2/N.
\end{equation}
Thus $HJ=K$, and \eqref{eq:two-scale-range} says exactly that
$H,J\to\infty$. Fix a smooth weight $W$ supported in $(1,2)$, and
write
$z_n=W(n/N)e(TF(n/N)+un+vn^2)$, extended by zero.
For a fixed $D>1$, put $L=\lfloor DH\rfloor$.
Expanding the square of the sum of $L$ translates and applying Cauchy
gives
\begin{equation}\label{eq:translated-cauchy}
 \left|\sum_nz_n\right|^2\le\frac{N+L+2}{L}
 \left\{\sum_n|z_n|^2+
   2\operatorname{Re}\sum_{h=1}^{L-1}(1-h/L)
                         \sum_nz_{n+h}\overline{z_n}\right\}.
\end{equation}
The diagonal has size $O_W(N^2/(DH))$, up to a negligible term.

For $h\le\epsilon H$, the correlation phase has second derivative
comparable to $Th/N^3=h/H^3$. By
\eqref{eq:second-test} and partial summation, the total absolute
contribution of these shifts inside the braces is
\begin{equation}\label{eq:small-shifts}
 \ll_W\sum_{h\le\epsilon H}
       \bigl(N\sqrt{h/H^3}+\sqrt{H^3/h}\bigr)
       \ll_W\epsilon^{3/2}N+H^2.
\end{equation}
Here $H^2=N/J=o(N)$.

Choose a smooth transition between $\epsilon H$ and $2\epsilon H$,
and consider the remaining shifts $h\asymp_{\epsilon,D}H$. Put
$\Delta=h/N$ and use the midpoint coordinate $x=(n+h/2)/N$.
Poisson summation in $n$ writes each correlation as
\begin{equation}\label{eq:poisson-correlation}
 N\sum_{j\in\mathbb Z}e(uh+jh/2)
 \int W(x+\Delta/2)\overline{W(x-\Delta/2)}
             e\bigl(T\Delta(F_\Delta(x)-\theta x)\bigr)\,dx,
\end{equation}
where
\[
 F_\Delta(x)=\frac{F(x+\Delta/2)-F(x-\Delta/2)}{\Delta},
 \qquad \theta=\frac{(j-2vh)H}{hJ}.
\]
The latter identity follows from $T\Delta=K^2(h/H)$.

Choose a compact interior enlargement of the support of $W$, and then
a buffered compact interval in the image of $F''$. Outside the buffered
slope interval, the phase derivative is bounded below by a constant
times $1+|\theta|$. Its second derivative is bounded and its third
derivative is $O(\Delta^{-1})$. Two integrations by parts give
\[
 O\bigl((T\Delta)^{-2}(1+\Delta^{-1})(1+|\theta|)^{-2}\bigr)
\]
for each integral. The sum of $(1+|\theta|)^{-2}$ over the translated
marks is $O(J+1)$, uniformly in $v$. After the factor $N$, the
nonstationary contribution is
\begin{equation}\label{eq:nonstationary}
 \ll_{\epsilon,D,W}NK^{-4}(1+K)(J+1)\ll K^{-1}
\end{equation}
per shift.

For slopes in the buffer, let
$x_*=(F'')^{-1}(\theta)$ and
\[
 G(\theta)=F'(x_*)-\theta x_*.
\]
Then $G''(\theta)=-1/F'''(x_*)$ is continuous and bounded away from
zero. Centered Taylor expansion gives, uniformly on the fixed
enlargement,
\begin{equation}\label{eq:centered-expansion}
 F_\Delta'=F''+o(\Delta),\qquad
 F_\Delta=F'+\frac{\Delta^2}{24}F'''+o(\Delta^2).
\end{equation}
The exact stationary point $x_\Delta$ satisfies
$x_\Delta=x_*+o(\Delta)$, because $F_\Delta''$ is positive and
bounded below. Its critical value, multiplied by $T\Delta$, is
\begin{equation}\label{eq:critical-action}
 T\Delta G(\theta)+\frac{T\Delta^3}{24}F'''(x_*)+o(1)
 =K^2sG(\theta)+\frac{s^3}{24}F'''(x_*)+o(1),\qquad s=h/H.
\end{equation}
More explicitly, let $\omega(r)$ denote the modulus of continuity of
$F'''$ on the enlargement. Averaging Taylor's formula for $F''$
over $[-\Delta/2,\Delta/2]$ cancels its linear term and bounds the
first error in \eqref{eq:centered-expansion} by
$\Delta\omega(\Delta)/4$. Averaging Taylor's formula for $F'$ gives
the bound $\Delta^2\omega(\Delta)/24$ for the second error.
If $F'''\ge m>0$, the mean value theorem now bounds
$|x_\Delta-x_*|$ by $\Delta\omega(\Delta)/(4m)$. At the exact
stationary point the first variation vanishes, so the resulting
error in the scaled action is
$O_F(T\Delta^3(\omega(\Delta)+\omega(\Delta)^2))=o(1)$.
This argument never differentiates $F'''$.

The stationary integral in \eqref{eq:poisson-correlation} has leading
factor
\begin{equation}\label{eq:stationary-factor}
 e(1/8)(T\Delta)^{-1/2}
       \left(\frac{|W(x_*)|^2}{\sqrt{F'''(x_*)}}+o(1)\right)
\end{equation}
times the exponential of \eqref{eq:critical-action}. This estimate
uses only the common modulus of continuity of $F_\Delta''$, inherited
by averaging $F'''$. For completeness, rescale
$x-x_\Delta$ by $\sqrt{T\Delta}$. On each bounded rescaled interval,
Taylor's formula gives uniform convergence to the quadratic phase and
constant amplitude. Outside radius $R$, the first derivative estimate
on the two sides gives $O(R^{-1})$ in rescaled units, since the second
derivative is positive and bounded below. Let the parameters tend to
their limit first and then let $R$ increase. The Gaussian integral is
$e(1/8)/\sqrt{F'''(x_*)}$ in the convention $e(t)=e^{2\pi it}$.
The same argument applies when the saddle is outside the support,
where the leading amplitude is zero.

There are $O_{\epsilon,D}(HJ)=O_{\epsilon,D}(K)$ relevant pairs
$(h,j)$. Since $N(T\Delta)^{-1/2}=H/\sqrt s$, the total of the
stationary remainders is $o(HK)=o(N)$. The leading term is $H$ times
a sum of the form \eqref{eq:homogeneous}: its continuous amplitude
contains $s^{-1/2}$, $|W(x_*)|^2/\sqrt{F'''(x_*)}$, the smooth
transition, the triangular weight, and
$e(s^3F'''(x_*)/24)$. Replacing $L/H$ by $D$ costs $o(1)$ in this
amplitude. The factor $e(jh/2)$ depends only on the two integer
parities and is a finite linear combination of characters in $(h,j)$.
Proposition~\ref{prop:homogeneous}, with $\nu=2v$, therefore makes
this leading part $o(N)$, uniformly in $u,v$.

Combining \eqref{eq:small-shifts}--\eqref{eq:stationary-factor}, first
let $\epsilon\downarrow0$ for fixed $D$. The off-diagonal part of the
braces in \eqref{eq:translated-cauchy} is $o_D(N)$. Since
$N^2/H=NT^{1/3}$,
\[
 \limsup\frac{|\sum_nz_n|^2}{NT^{1/3}}\ll_W D^{-1}.
\]
Now let $D\to\infty$. This proves the weighted conclusion.

To pass to sharp intervals, first note a uniform bound for sums over
an interval of length at most $\delta N$. Pad a shorter support to
length $\delta N$ and use translated Cauchy with shift length
$\lfloor H\rfloor$. The second derivative estimate for the
correlations gives
\begin{equation}\label{eq:short-interval-cost}
 |S|^2\ll_F\delta^2N^2/H+\delta NH.
\end{equation}
This holds for all large $N$ at fixed $\delta$; the same bound applies
to weights of uniformly bounded variation. Relative to $N^2/H$, the
second term is $O(\delta/J)$.
For any sequence of sharp intervals, pass to a subsequence with
convergent normalized endpoints. Approximate the limiting indicator
by one fixed smooth interior weight. Its difference from the actual
indicator is supported on a bounded number of intervals of length
$O(\delta N)$, with uniformly bounded variation. The weighted result
and \eqref{eq:short-interval-cost}, followed by $\delta\downarrow0$,
prove \eqref{eq:two-scale-conclusion}.

For a compact $C^3$ family, pass to a convergent subsequence of phases.
On the interior support the inverse branches of $F''$ share a buffered
slope neighborhood. All Taylor moduli, nonstationary constants and
continuous amplitudes used above are uniform. The convergent-family
part of Proposition~\ref{prop:homogeneous} proves the claimed
compact-family uniformity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Take $N=M$ and $T=M^2$ in Theorem~\ref{thm:two-scale} and replace
$F(t)$ on $[0,1]$ by $F(t-1)$ on $[1,2]$. Translating the integer
index by $M$ changes a linear and quadratic twist only by another such
twist and a constant. The scale is
$\sqrt M(M^2)^{1/6}=M^{5/6}$. The compact-family assertion is
preserved by this translation.
\end{proof}

\begin{remark}
The interior conditions in \eqref{eq:two-scale-range} make both lattice
scales $H$ and $J$ diverge. They are part of the theorem. In fact no bound on the lower three Taylor
coefficients is needed for the uniform conclusion. Suppose
$a\le|F'''|\le b$ and the third derivatives alone share a common
modulus of continuity. Subtract from $F$ its quadratic Taylor
polynomial at 1. Integrating the third derivative bounds all lower
derivatives of the normalized phases; Arzel\`a--Ascoli then gives
precompactness in $C^3$. Restoring the polynomial contributes only
a constant and changes the already free linear and quadratic twists.
The compact-family conclusion therefore applies modulo all quadratic
polynomials. For example a common bound on $F^{(4)}$, together with
the third-derivative band, suffices. By contrast, Theorem~\ref{thm:sharp} imposes just a band
on the third derivative, not bounds on the free quadratic and lower
terms and not a common modulus of continuity. Even the length-dependent
extremizers with bounded lower derivatives constructed above need not
be precompact in $C^3$.
\end{remark}

\begin{corollary}[Fixed phases with finitely many zeros of finite type]
\label{cor:flat-points}
Let $F\in C^3([1,2])$. Suppose $F'''$ is nonzero outside a finite
set and that, near each zero $x_0$, there is a real $r>0$ with
$|F'''(x)|\asymp |x-x_0|^r$. In the two-sided range
\eqref{eq:two-scale-range} the conclusion \eqref{eq:two-scale-conclusion}
holds if and only if, for each such $r$,
\[
 N^{1/2}T^{-1/6-1/(r+3)}\longrightarrow0.
\]
In particular this extra condition is automatic throughout the
two-sided range when all $r\le3$, and at $T=N^2$ it holds when
all $r<9$. Necessity here concerns each individual phase, with the supremum over
subintervals and twists in \eqref{eq:two-scale-conclusion}; it is not
a necessity assertion for the untwisted sum on its full interval.
\end{corollary}
\begin{proof}
Fix a small $\delta>0$. On the closed intervals outside the
$\delta$-neighborhoods, the preceding fixed-phase result applies.
For example extend the third derivative on each such interval by
its boundary constants to the rest of $[1,2]$ and integrate three
times matching the old jets; a negative sign is handled by
conjugation. There are finitely many pieces and their contribution
is $o_{F,\delta}(\sqrt N T^{1/6})$, uniformly in sharp subintervals
and the two twists.

Near a zero of type $r$ split on either side into dyadic shells
$|n/N-x_0|\asymp u$, down to $u_*=T^{-1/(r+3)}$; bound the
remaining central interval trivially by $O(1+Nu_*)$.
On a shell or its intersection with a sharp interval the length
is $O(1+Nu)$ and the third derivative in the integer variable has
size $\lambda\asymp T N^{-3}u^r$ and fixed sign. The
Gritsenko--Sargos bound \cite{Gritsenko,Sargos1995}, in the form
\cite[\S1.1, (1.2)--(1.3)]{RobertSargos2003}, gives
\[
 \ll_F \sqrt N T^{1/6}u^{1+r/6}
              + NT^{-1/3}u^{-r/3}+1.
\]
It is uniform in the quadratic and linear twists, which leave the
third derivative unchanged. For longer shells, the classical three
terms in (1.2) are dominated by the first as soon as the shell
length exceeds $\lambda^{-2/3}$; thus no short-sum range has
been extrapolated. The two shell sums are geometric in opposite
directions. The first contributes
$O_F(\sqrt N T^{1/6}\delta^{1+r/6})$, and the second
$O_F(NT^{-1/(r+3)})$; the $O(\log(2T))$ roundings are negligible.
The assumed limit makes the latter and the core negligible after
division by $\sqrt N T^{1/6}$. Let $\delta\downarrow0$.

For necessity, fix any zero $x_0$ of type $r$ for this very $F$.
If $P_2$ is its quadratic Taylor polynomial there, Taylor's formula
with integral remainder gives
\[
 |F(x)-P_2(x)|\le C_F|x-x_0|^{r+3}.
\]
This needs no derivative of order $r+3$: integrate the bound for
$F'''$ three times, also on a one-sided interval at a boundary zero.
Choose the real twists $u,v$ to cancel the linear and quadratic
coefficients of $TP_2(n/N)$ and discard its constant phase. On an
interval in $[1,2]$ extending a distance $c_F T^{-1/(r+3)}$ to
one side of $x_0$, the remaining phase has modulus at most $1/8$
if $c_F$ is sufficiently small. The real parts give a sum of
modulus $\gg_F NT^{-1/(r+3)}-O(1)$. Along any subsequence on
which the stated ratio stays bounded below this is not little-$o$
of $\sqrt N T^{1/6}$. Thus each zero separately forces its condition.

The twists are not always needed: at an interior $x_0$,
$F(x)=\operatorname{sgn}(x-x_0)|x-x_0|^{r+3}$ has vanishing
quadratic jet and nonnegative third derivative. At $T=N^2$, the
case $r=9$ can saturate $N^{5/6}$; the smooth polynomial
$F(x)=(x-x_0)^{13}$ ($r=10$) gives $\gg N^{11/13}$, larger
than $N^{5/6}$.
\end{proof}

\section{Finite derivative neighborhoods}\label{sec:finite-depth}

The preceding lower construction leaves the first two derivatives free.
We now keep every derivative through a fixed order close to a prescribed
model. The allowed quadratic coefficient can then be much smaller than
one. We use period averaging for large shifts and the first derivative
test for small shifts. Only one interior interval of curvature is needed.

For an integer $k\ge2$, a real $F_0\in C^k([1,2])$ and $\Delta>0$, put
\[
 \mathcal C_k(\Delta)=
 \left\{F\in C^k([1,2],\mathbb R):
  \|F^{(j)}-F_0^{(j)}\|_\infty\le\Delta\quad(1\le j\le k)\right\}.
\]
The additive constant in $F_0$ has no effect on any modulus below.

\begin{theorem}\label{thm:finite-depth}
For each fixed $k\ge2$, $F_0\in C^k([1,2])$ and $\Delta>0$, there is
$C_*=C_*(k,F_0,\Delta)$ such that, for all sufficiently large real
$N$ and every real $T\ge C_*N$,
\begin{equation}\label{eq:finite-depth-lower}
 \sup_{F\in\mathcal C_k(\Delta)\cap C^\infty}
 \left|\sum_{N\le n\le2N}e(TF(n/N))\right|
 \gg_{k,F_0,\Delta}
             \min\{N,\sqrt T,\sqrt N\,T^{1/(2k)}\}.
\end{equation}
For the model $F_0'(u)=u^{-\sigma}$ with fixed $\sigma>0$ and
sufficiently small fixed $\Delta$, the reverse upper bound holds
over all sharp subintervals when $k=2$ or $k=3$. For every $k\ge2$ it
also holds in the two outer ranges
$T\le N^{k/(k-1)}$ and $T\ge N^k$, within the stated range for $T$.
\end{theorem}

\subsection{The physical scale and the direct fourth moment}

Set
\begin{equation}\label{eq:finite-scales}
 d=T/N^2,\qquad
 Y=\left\lceil\max\{1,NT^{-1/k},d^{-1}\}\right\rceil,
 \qquad dY\ge1.
\end{equation}
Then $N/\sqrt Y$ is comparable to the right-hand side of
\eqref{eq:finite-depth-lower}. By choosing $C_*$ large and then $N$
large, we can make $Y/N$ smaller than any prescribed positive
constant, uniformly for $T\ge C_*N$.

Take one polynomial $P$ within $\Delta/4$ of the prescribed $F_0$
in $C^k$, with $P''(3/2)\ne0$. Indeed approximate the continuous
$k$th derivative uniformly by a polynomial, integrate $k$ times
matching the initial jets, and if necessary add an arbitrarily small
quadratic. Fix an interval $J_0$ compactly inside $(1,2)$ on which
$P''$ has a constant sign and is bounded away from zero.

Take $w\in C_c^\infty(-1/4,1/4)$ with $0\le w\le1$ and $w(0)=1$.
Choose integer centers $x_j$ in the middle half of $N J_0$, spaced
by $Y$, and put $w_j(x)=w((x-x_j)/Y)$. The preceding choice of
$C_*$ and $N$ ensures that there are $\gg_{J_0} N/Y$ disjoint tiles
contained in $N J_0$. On each,
\begin{equation}\label{eq:tile-mass}
                 \sum_n w_j(n)^2\asymp Y,
\end{equation}
also for bounded $Y$, since the center is integer and $w(0)=1$.
Let $a$ be uniform on $[0,1]$ and $b$ independent with a bounded
probability density $\chi$ supported on $[-b_0,b_0]$. Choose $b_0$
so that $P''+2b$ has the same sign and is bounded away from zero
throughout $J_0$ for these $b$. Decreasing $b_0$ and increasing
$C_*$ as needed makes the $C^k$ cost of $(aN/T)u+bu^2$ at most
$\Delta/4$. Set
\[
 f_{a,b}(x)=TP(x/N)+a x+b d x^2,\qquad
 S_j(a,b)=\sum_n w_j(n)e(f_{a,b}(n)).
\]
We claim uniformly in the tiles that
\begin{equation}\label{eq:finite-moments}
 \mathbb E|S_j|^2\asymp Y,\qquad \mathbb E|S_j|^4\ll Y^2.
\end{equation}
Integration in $a$ proves the first assertion. For the second, the
Fourier coefficient of $|S_j|^2$ at the shift $h$ is, up to a constant
of modulus one in $n$,
\[
 \begin{aligned}
 C_h(b)&=\sum_n W_h(n)\,
 e\bigl(T[P((n+h)/N)-P(n/N)]+2b d h n\bigr),\\
 W_h(n)&=w_j(n+h)\overline{w_j(n)}.
 \end{aligned}
\]
Parseval in the \emph{same} $a$ gives
$\mathbb E|S_j|^4=\sum_h\int|C_h(b)|^2\chi(b)\,db$.
There are $O(Y)$ shifts, the zero shift costs $O(Y^2)$, and the
negative shifts have the same squared moduli as the positive ones.

If $dh\ge c_0>0$, substitute $v=2dhb$ in this integral. The
polynomial in $e(v)$ has squared integral $\sum_n|W_h(n)|^2\ll Y$
over each full period. Covering the image of $[-b_0,b_0]$ with
at most $1+\lceil4b_0dh\rceil$ periods gives a bound
$O((1+(dh)^{-1})Y)=O_{c_0}(Y)$ per shift. If $0<dh<c_0$, the
derivative of its original phase in the summation variable is
\[
 dh\left(2b+\int_0^1P''((x+sh)/N)\,ds\right).
\]
Both endpoints and hence the whole segment are in $N J_0$ where
$W_h$ is supported. For $c_0$ sufficiently small the derivative
has distance $\gg dh$ from any integer: its magnitude is between
positive constant multiples of $dh$ and is at most $1/4$. It is
monotone on $O_P(1)$ intervals since it is a polynomial of fixed
degree (a constant derivative is allowed). The first derivative test
and partial summation, using $\|W_h\|_\infty+\operatorname{Var}(W_h)
\ll_w1$, give $|C_h(b)|\ll_P(dh)^{-1}$.
The sum of their squares is $O(d^{-2})=O(Y^2)$ because $dY\ge1$.
Together the two ranges prove \eqref{eq:finite-moments}.

The curvature choice matters for this proof. If $P=0$, $d=1/Y$
and $\chi$ is positive near zero, then for $1\le h\le cY$ and
$|b|\le c/h$ the phases of $C_h(b)$ vary by less than $1/8$
across the whole tile for sufficiently small $c$. Positivity of $w$
on a neighborhood of its center gives $|C_h(b)|\gg Y$ there.
These shifts alone give $\mathbb E|S_j|^4\gg Y^2\log(2Y)$.
This is why a small quadratic adjustment was allowed in $P$ when the
reference model itself has zero curvature.

\subsection{Assembly and matching upper estimates}

\begin{proof}[Proof of Theorem~\ref{thm:finite-depth}]
H\"older and \eqref{eq:finite-moments} imply
$\mathbb E|S_j|\gg\sqrt Y$. Hence one common pair $a,b$ satisfies
$\sum_j|S_j|\gg N/\sqrt Y$. Choose signs
$\delta_j$ by \eqref{eq:projection}, and define
\begin{equation}\label{eq:finite-assembled-phases}
 F_\pm(u)=P(u)+(aN/T)u+bu^2
        \pm\frac1{2\pi T}\sum_j\delta_j\arcsin(cw_j(Nu)).
\end{equation}
For $1\le l\le k$, the last term has derivative bounded by
\[
               C_{w,k}c(N/Y)^l/T\le C_{w,k}c.
\]
Here $Y\ge NT^{-1/k}$, $N/Y\ge1$ for the chosen threshold, and
the supports are disjoint. A fixed small $c>0$ makes both phases
members of $\mathcal C_k(\Delta)$. Their full sharp sums differ
exactly by $2ic\sum_j\delta_jS_j$. Thus at least one has modulus
$\gg N/\sqrt Y$, proving \eqref{eq:finite-depth-lower}.

For the upper bounds assume $F_0'(u)=u^{-\sigma}$ and make $\Delta$ small enough that the second
derivative remains comparable in magnitude to $F_0''$.
Equation~\eqref{eq:second-test} gives
\[
              |S|\ll\sqrt T+N/\sqrt T\ll\sqrt T
                  \qquad(T\ge N),
\]
on every sharp subinterval; the trivial bound is $O(N)$.
For $k=3$, the third derivative is also positive and comparable to
that of the model. If $N^{3/2}\le T\le N^3$, put
$\lambda=T/N^3$ and $U=\lceil\lambda^{-1/3}\rceil$.
Translated Cauchy and the second derivative bound for the correlation
phase give
\[
 |S|^2\ll\frac{N^2}{U}
       +\frac NU\sum_{1\le h\le U}
                  \bigl(N\sqrt{h\lambda}+(h\lambda)^{-1/2}\bigr)
 \ll N^2\lambda^{1/3}+N\lambda^{-1/3}
 \ll NT^{1/3}.
\]
The correlation is taken on the actual intersection of the shifted
sharp intervals, so zero extension causes no differentiability issue.
Together these estimates give the claimed upper bound for $k=3$.
For $k=2$, $\min(N,\sqrt T)$ already has the required size.
For larger $k$, the same two elementary bounds agree with the
right-hand side of \eqref{eq:finite-depth-lower} when
$T\le N^{k/(k-1)}$ or $T\ge N^k$.
\end{proof}

\begin{corollary}\label{cor:depth-obstruction}
At $T=N^2$, the lower bound in
\eqref{eq:finite-depth-lower} is $N^{1/2+1/k}$.
Consequently a bound $O(\sqrt N\,T^\epsilon)$ uniform on a fixed
neighborhood $\mathcal C_k(\Delta)$ requires
$k\ge1/(2\epsilon)$. If the target at $T=N^2$ is instead written
$O(N^{1/2+\epsilon})$, it requires $k\ge1/\epsilon$.
\end{corollary}

\begin{proof}
Insert $T=N^2$ and compare powers of $N$. The neighborhood tolerance
and the implied constant are fixed before $N$ tends to infinity.
\end{proof}

This is a necessary condition on the depth, not an obstruction to
bounds using all fixed derivatives. For example, in
\cite[Definition~4.1 and Lemma~4.3]{ExpDB} the upper-bound
formulation permits a tolerance and a cutoff $P$ depending on
$\epsilon$ and $\sigma$; the highest derivative controlled there is
$P+1$. In the square-root case at $N=T^{1/2}$, the necessary
condition above is $P+1\ge1/(2\epsilon)$, which is compatible with
that order of quantifiers. No matching upper estimate in the
interior range for $k>3$ is asserted here.

\begin{corollary}\label{cor:depth-category}
Fix $k\ge2$, a positive null sequence $\omega_N$ and a sequence
$T_N/N\to\infty$, with $N$ integral. Put
$B_{N,k}=\min(N,\sqrt{T_N},\sqrt N\,T_N^{1/(2k)})$.
There is a dense residual set in $C^k([1,2],\mathbb R)$ on which
\[
 \limsup_{N\to\infty}
 \frac{\bigl|\sum_{N\le n\le2N}e(T_N F(n/N))\bigr|}
      {\omega_N B_{N,k}}=\infty .
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:finite-depth} at the center of any open
$C^k$ ball with sufficiently small tolerance. Match the additive
constant at $1$ to enter the ball without changing the sum's modulus;
$T_N/N\to\infty$ eventually passes its fixed threshold. For each
$j,L\ge1$ the union over $N\ge j$ where the quotient exceeds $L$
is dense by this construction and open by continuity. Intersecting
over integer $j,L$ proves the result, in the $C^k$ rather than
$C^\infty$ topology, for the two given sequences.
\end{proof}

\section*{Use of AI}
This manuscript is primarily AI-generated, arising from mathematical
research investigations directed by the author. OpenAI's GPT-6 Pro was
used in earlier manuscript preparation, and GPT-6.2 Astra was used in
further literature review and revision.
\bibliographystyle{amsplain}
\bibliography{references}
\end{document}